\pdfoutput=1
\documentclass[11pt]{amsart}
\usepackage{amssymb,amsmath,booktabs,array}
\usepackage[margin=1in]{geometry}
\usepackage{tikz}
\usetikzlibrary{shapes.misc,patterns,shapes.geometric}
\definecolor{openK}{gray}{0.92}
\definecolor{ruledBefore}{RGB}{236,170,166}
\definecolor{ruledNow}{RGB}{194,44,40}
\definecolor{holdsK}{RGB}{32,215,72}
\usepackage[export]{adjustbox}
\usepackage{graphicx}
\usepackage{hyperref}
\hypersetup{pdftitle={Smale's mean value constant (1981) exceeds 1.1559}, pdfauthor={Dave Goel}, colorlinks=true, urlcolor=blue, linkcolor=black, citecolor=black}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\D}{\mathbb D}
\newcommand{\cS}{\mathcal S}

\title{Smale's mean value constant (1981) exceeds 1.1559}
\author{Dave Goel}\date{}
\dedicatory{\upshape\small \href{https://doi.org/10.5281/zenodo.23731801}{October 28, 2026}\textsuperscript{\normalfont 1} \textperiodcentered{} \href{https://mathpreprints.org/UQPGO.WFRKR}{mathpreprints.org/UQPGO.WFRKR}}

\usepackage{enumitem}
\usepackage{xurl}
\begin{document}

\begin{abstract}
Smale's mean value constant $K^*$ is the smallest number $K$ such that, for every complex polynomial $P$ of degree at least $2$ and
every point $z$ with $P'(z)\neq0$, some critical point $\zeta$ of $P$ satisfies $|P(z)-P(\zeta)|\le K\,|z-\zeta|\,|P'(z)|$. We prove
that $K^*>1.1559837$; the best bound proved before, $K^*>1.1018$, is due to Jatar and Ng. The best constant for polynomials of degree $d$ also
exceeds $1.1559837$, for all large $d$. We use the criterion of Jatar and Ng: $K^*\ge1/B(0)$ whenever $W$ is an injective holomorphic
function on the unit disk with $W(0)=0$, $B$ is a finite product of automorphisms of the disk with $B(0)>0$, and the derivative of
$WB$ has no zero in the disk. We construct such a pair explicitly, with two factors in $B$, from a polynomial of degree $18$, and we
verify the required properties in exact arithmetic. In a later paper, the author proved that $K^*$ equals $4$ exactly.\footnotemark[2]
\end{abstract}

\subjclass[2020]{Primary 30C10; Secondary 30C15, 30C45, 30J10}
\keywords{Smale's mean value conjecture, univalent functions, Blaschke products}

\maketitle
\thispagestyle{empty}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://github.com/david44hello/paper_smale-mean-value-constant-exceeds-1-1559/tree/main/timestamps}{timestamp proofs} on GitHub):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-10-29, 03:50 UTC} --- v1.90: \href{https://doi.org/10.5281/zenodo.23731801}{doi:10.5281/zenodo.23731801} (latest \href{https://doi.org/10.5281/zenodo.23731800}{23731800})
\item \textbf{2026-11-10, 02:28 UTC} --- v3.81: \href{https://doi.org/10.5281/zenodo.24096098}{doi:10.5281/zenodo.24096098} $\cdot$ \href{https://hexagonmath.org/2611.00258}{Hexagon 2611.00258}
\item \textbf{2026-12-22, 17:04 UTC} --- v4: \href{https://doi.org/10.5281/zenodo.25536221}{doi:10.5281/zenodo.25536221} $\cdot$ \href{https://github.com/david44hello/paper_smale-mean-value-constant-exceeds-1-1559/tree/v4}{GitHub v4}
\item \textbf{2026-12-24, 04:18 UTC} --- v5: \href{https://doi.org/10.5281/zenodo.25586775}{doi:10.5281/zenodo.25586775} $\cdot$ \href{https://github.com/david44hello/paper_smale-mean-value-constant-exceeds-1-1559/tree/v5}{GitHub v5}
\end{itemize}
Expanded version, with further results~\cite{GoelLong}, first public 2026-10-24, 05:30 UTC: \url{https://doi.org/10.5281/zenodo.23597020}

\noindent Repository with the programs and data of Section~\ref{sec:pair}: \url{https://github.com/david44hello/papers_supporting_materials/tree/smale-mean-value-constant-v2.90/smale-mean-value-constant}}
\footnotetext[2]{\raggedright Lean~4 source: \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\tiny}\url{https://github.com/david44hello/paper_smale-mean-value-constant-exceeds-1-1559/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}\label{sec:intro}

Smale's mean value constant $K^*$ is the smallest number $K$ with the following property: for every complex polynomial $P$ of degree
at least $2$ and every point $z$ with $P'(z)\neq0$, some critical point $\zeta$ of $P$ (a zero of $P'$) satisfies
$|P(z)-P(\zeta)|\le K\,|z-\zeta|\,|P'(z)|$. We prove that $K^*>1.1559837$. The best lower bound proved before was
$K^*>1.1018$, due to Jatar and Ng~\cite{JatarNg2026b}. After the first version of this paper, the author proved that
$K^*=4$~\cite[Thm.~1.1]{GoelK4}.

\begin{figure}[t!]
\centering
\begin{tikzpicture}[x=2.6cm,y=0.8cm,font=\small]
  \foreach \yy in {2.5,1.25,0} {
    \fill[openK] (1,\yy) rectangle (4,\yy+0.6);
    \fill[ruledBefore] (1,\yy) rectangle (1.1018586,\yy+0.6);
  }
  \fill[ruledNow] (1.1018586,1.25) rectangle (1.1559837,1.85);
  \fill[ruledBefore] (1,0) rectangle (4,0.6);
  \foreach \yy in {2.5,1.25,0} \draw[line width=0.6pt] (1,\yy) rectangle (4,\yy+0.6);
  \node[left,align=right,inner sep=9pt] at (1,2.8) {\textbf{(a) Before this paper}\\[-1pt]\scriptsize Smale \cite{Smale1981}; Jatar and Ng \cite{JatarNg2026b}};
  \node[left,align=right,inner sep=9pt] at (1,1.55) {\textbf{(b) This paper}\\[-1pt]\scriptsize Theorem~\ref{thm:intro}};
  \node[left,align=right,inner sep=9pt] at (1,0.3) {\textbf{(c) Later}\\[-1pt]\scriptsize Goel \cite{GoelK4}};
  \node at (2.6,2.8) {$1.1018<K^*\le4$};
  \node at (2.6,1.55) {$1.1559<K^*\le4$};
  \node at (2.6,0.3) {all values below $4$ ruled out};
  \filldraw[fill=white,draw=black,line width=0.8pt] (1,2.8) circle (3.2pt);
  \node[star,star points=5,star point ratio=2.25,fill=holdsK,draw=black,line width=0.7pt,inner sep=2.8pt] at (4,0.3) {};
  \node[right,inner sep=10pt] at (4,0.3) {$K^*=4$};
  \draw[line width=0.6pt] (1,-0.3) -- (4,-0.3);
  \foreach \kk in {1,2,3,4} \draw[line width=0.6pt] (\kk,-0.23) -- (\kk,-0.37) node[below,font=\footnotesize] {$\kk$};
\end{tikzpicture}
\caption{What is known about $K^*$, to scale. Each bar runs from $1$, the value Smale conjectured (white dot), to $4$, his upper bound of
1981. Red marks the values that are ruled out, bold red those that this paper rules out first, and grey the values that remained
possible. The green star is the value $K^*=4$, which the author proved after the first version of this paper~\cite{GoelK4}.}\label{fig:known}
\end{figure}

\subsection*{Smale's mean value problem}
For $d\ge2$ let $\mathcal P_d$ be the set of complex polynomials $p$ of degree $d$ with $p(0)=0$ and $p'(0)=1$. Every critical point
$\beta$ of such a $p$ is nonzero, as $p'(0)=1$, and we put
\[
  m(p)=\min_{p'(\beta)=0}\frac{|p(\beta)|}{|\beta|},\qquad K(d)=\sup_{p\in\mathcal P_d}m(p),\qquad K^*=\sup_{d\ge2}K(d).
\]
If $P$ is a polynomial of degree $d$ and $P'(z)\neq0$, then $p(u)=(P(z+u)-P(z))/P'(z)$ lies in $\mathcal P_d$, and its critical
points are the points $\beta=\zeta-z$ with $\zeta$ a critical point of $P$. So $K(d)$ is the best constant $K$ in the inequality
\begin{equation}\label{eq:smale}
  \Bigl|\frac{P(z)-P(\zeta)}{z-\zeta}\Bigr|\le K\,|P'(z)|\qquad\text{for some critical point $\zeta$ of $P$},
\end{equation}
over all polynomials $P$ of degree $d$ and all $z$ with $P'(z)\neq0$, and $K^*$ is the best constant over all degrees:
\emph{Smale's mean value constant}. In words, \eqref{eq:smale} says that the mean rate of change of $P$ between $z$ and some
critical point $\zeta$ is at most $K$ times its rate of change at $z$; hence the name.

Smale proved~\eqref{eq:smale} with $K=4$~\cite{Smale1981}, so $K^*\le4$. The polynomial $p(z)=z-z^d/d$ gives $K(d)\ge{(d-1)/d}$ (its
critical points $\beta$ are the $(d-1)$-st roots of unity, and $p(\beta)/\beta=1-\beta^{d-1}/d=(d-1)/d$ at each). Smale
conjectured that $K^*=1$, and even that $K(d)={(d-1)/d}$ for every $d$; this is \emph{Smale's mean value conjecture}. The mean value
problem is the first of the additional problems in Smale's list of problems for the next century~\cite{Smale2000}. The equality $K(d)={(d-1)/d}$ holds for $d\le4$ (Tischler~\cite{Tischler1989}; see
also~\cite[Sect.~7.2]{RahmanSchmeisser2002}), and Crane announced a
computer-assisted proof for $d=5$~\cite[Sect.~1]{Crane2007}. Every later improvement of the constant $4$ is a bound for $K(d)$ that depends on $d$. For example, Beardon, Minda and Ng proved $K(d)\le4^{(d-2)/(d-1)}$ using an estimate for the
hyperbolic metric~\cite{BeardonMindaNg2002}; Conte, Fujikawa and Lakic proved $K(d)\le4(d-1)/(d+1)$ using Bieberbach's bound for
the second coefficient of univalent functions~\cite{ConteFujikawaLakic2007}; Fujikawa and Sugawa combined the two
methods~\cite{FujikawaSugawa2006}; and Crane proved $K(d)<4-2.263/\sqrt d$ for $d\ge8$~\cite{Crane2007}. All these bounds tend to $4$
as $d\to\infty$, so none of them improves the bound $K^*\le4$ for the constant itself; in fact $K^*=4$~\cite{GoelK4}. Crane also showed that $K(d)$ is nondecreasing in
$d$~\cite{Crane2006}.

Smale's conjecture is false: a proof that $K^*>1$ was made public in September 2026~\cite{LeanMVP2026};
it shows that some $p$ has $m(p)>1$, but does
not make the degree of $p$ explicit. Jatar and Ng~\cite{JatarNg2026b} then recast the problem in terms of pairs of a univalent (holomorphic and injective) map
of the unit disk and a finite Blaschke product, that is, a constant of modulus $1$ times a product of finitely many conformal automorphisms of the
disk (Section~\ref{sec:pairs}), and proved
\[
  K^*\ge\sqrt{8081/6656}=1.1018586\ldots;
\]
this bound comes from an explicit pair. (In~\cite{JatarNg2026b},
$m(p)$, $K(d)$ and $K^*$ are written $S(P)$, $\mathcal M_d$ and $\mathcal M$.) Adamczewski and Colbrook~\cite{AdamczewskiColbrook2026} explain the mechanism behind the proof in~\cite{LeanMVP2026} and give an explicit polynomial $p$ of degree $29\,984$ with $m(p)>1.0000004$, verified by interval arithmetic; it gives $K(d)>1$ for every $d\ge29\,984$.

\subsection*{Main result}
The table and Figure~\ref{fig:known} compare the best earlier bounds with ours.

\begin{center}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.48\textwidth}@{\hspace{0.04\textwidth}}>{\raggedright\arraybackslash}p{0.45\textwidth}@{}}
\toprule
\textbf{Best result before this paper} & \textbf{New result}\\
\midrule
$K^*>1.1018$~\cite[Thm.~1.3]{JatarNg2026b}; $K^*>1.1030$, stated without
  proof in~\cite[Rem.~6.7]{JatarNg2026b} & $K^*>1.1559837$ (Theorem~\ref{thm:main})\\[3pt]
$K(d)>1.1018$ for all large $d$~\cite[Thm.~1.3]{JatarNg2026b} & $K(d)>1.1559837$ for all large
  $d$ (Corollary~\ref{cor:Kd})\\
\bottomrule
\end{tabular}
\end{center}

\begin{theorem}\label{thm:intro}
Smale's mean value constant satisfies $K^*\ge\sqrt\Lambda$, where $\Lambda$ is the rational number
\[
  \Lambda=\frac{2679525219362263370274816001747955444675871769085742015997}
               {2005184811347697816912979513414954793585480256604979855360}
\]
and $\sqrt\Lambda=1.15598372919\ldots$; in particular $K^*>1.1559837$, and $K(d)>1.1559837$ for all sufficiently large $d$.
\end{theorem}

The bound comes from a single explicit \emph{admissible pair} $(W,B)$ in the sense of Jatar and Ng (Definition~\ref{def:admissible}): $W$ is
a univalent map of the unit disk with $W(0)=0$ and $W'(0)=1$, $B$ is a finite Blaschke product with $B(0)>0$, and the derivative of $WB$
has no zero in the disk. Every such pair gives $K^*\ge1/B(0)$ (Theorem~\ref{thm:JN}). Our $B$ has degree two: it is a product of two
automorphisms of the disk. We build the pair from a polynomial $Q$ of degree $18$, whose derivative has a zero of order $5$ at $z=1$, by a
construction of Jatar and Ng~\cite[Lemma~6.2]{JatarNg2026b} that we extend from one zero of $B$ to several (Lemma~\ref{lem:kzero}). The coefficients of $Q$ and the zeros of $Q$ used in the construction are Gaussian rationals, that is, numbers $r+si$ with $r,s\in\mathbb Q$. That the
pair has the required properties reduces, by Dieudonn\'e's univalence criterion and the Schur--Cohn test for zeros in the closed disk (both recalled in Section~\ref{sec:certificate}), to four finite checks
(Lemma~\ref{lem:certify}); the main check says that a certain polynomial of degree $578$ in one real variable has no zero in $[-1,1]$.
All four checks are made in exact arithmetic, on the exact data printed in Section~\ref{sec:pair}. An expanded version of this paper, with further results, is posted on Zenodo~\cite{GoelLong}.

\section{Admissible pairs}\label{sec:pairs}

Let $\D=\{|w|<1\}$ be the unit disk and $\cS$ the class of univalent (holomorphic and injective) maps $W$ of $\D$ with $W(0)=0$
and $W'(0)=1$. For $a\in\D$ let $B_a(w)=(w-a)/(1-\bar aw)$. A \emph{finite Blaschke product of degree $k\ge0$} is a function
$B=\lambda B_{a_1}\cdots B_{a_k}$ with $|\lambda|=1$ and $a_1,\dots,a_k\in\D$.

\begin{definition}[{\cite[Def.~1.1]{JatarNg2026b}}]\label{def:admissible}
An \emph{admissible pair} is a pair $(W,B)$ of a map $W\in\cS$ and a finite Blaschke product $B$ with $B(0)>0$ such that the
derivative $(WB)'$ has no zero in $\D$. We write $\sigma_k$ for the supremum of $1/B(0)$ over the admissible pairs with
$\deg B\le k$.
\end{definition}

\begin{theorem}[Jatar and Ng]\label{thm:JN}
For every admissible pair $(W,B)$ and every $A<1/B(0)$ there is a polynomial $p\in\mathcal P_d$, for some $d\ge2$, with
$m(p)>A$~\cite[Prop.~4.2]{JatarNg2026b}.
Hence $K^*\ge1/B(0)$ for every admissible pair.
\end{theorem}

The condition in Definition~\ref{def:admissible} concerns the open disk only: if $WB$ extends holomorphically across the unit
circle, $(WB)'$ may vanish there. The pair of Section~\ref{sec:pair} has such a zero, of order $5$. It is still admissible, and~\cite[Prop.~4.2]{JatarNg2026b}
is stated for every admissible pair. Its proof first reduces to pairs with no zero of $(WB)'$ on the closed disk~\cite[Lemma~2.1]{JatarNg2026b}, as follows. Let $B$ be nonconstant, and let $t<1$ satisfy $t>B(0)$ and $t>|B(z)|$ at every critical point $z$ of $B$ in $\D$. Then the set
$\Omega_t=\{z\in\D:|B(z)|<t\}$ is a Jordan domain containing $0$, with real-analytic boundary and closure in $\D$. Let $\psi_t$ map $\D$ conformally onto
$\Omega_t$ with $\psi_t(0)=0$ and $\psi_t'(0)>0$. Then $\psi_t$ extends conformally across the circle, and $(W^{(t)},B^{(t)})=\bigl(W\circ\psi_t/\psi_t'(0),\,B\circ\psi_t/t\bigr)$ is an admissible
pair. Moreover $(W^{(t)}B^{(t)})'=(WB)'(\psi_t)\,\psi_t'/(t\psi_t'(0))$ has no zero even on the closed disk, and $1/B^{(t)}(0)=t/B(0)$ tends to
$1/B(0)$ as $t\to1$.

\begin{remark}[From polynomials to pairs]\label{rem:converse}
The link between pairs and polynomials is easiest to see by going from polynomials to pairs~\cite[Prop.~3.1]{JatarNg2026b}. Let
$p\in\mathcal P_d$ with $m(p)>1$, let $1<R<m(p)$, put $q(w)=p(w)/w$, and let $\Omega$ be the component of $\{|q|<R\}$ that
contains $0$ (note $q(0)=1$); it is bounded, as $q$ is a nonconstant polynomial ($d\ge2$), and simply connected, by the
maximum principle. Let $\psi$ map $\D$ conformally onto $\Omega$ with
$\psi(0)=0$ and $\psi'(0)=\kappa>0$, and put $W=\psi/\kappa$ and $B=(q\circ\psi)/R$. Then $W\in\cS$ and $B(0)=1/R$. Moreover $B$ is a finite
Blaschke product: since $|q|<R$ in $\Omega$ and $|q|=R$ on $\partial\Omega$, it maps $\D$ into $\D$ with $|B(z)|\to1$ as
$|z|\to1$, and every such holomorphic map is a finite Blaschke product. Finally $(WB)'=p'(\psi)\,\psi'/(\kappa R)$ has no zero in
$\D$, since every critical point $\beta$ of $p$ has $|q(\beta)|\ge m(p)>R$ and so lies outside $\Omega$. So $(W,B)$ is admissible
with $1/B(0)=R$; letting $R\to m(p)$ gives $m(p)\le\sup_k\sigma_k$. This also holds when $m(p)\le1$, since the admissible
pair $W(w)=w$, $B=1$ gives $\sigma_k\ge1$ for every $k$. Hence $K^*\le\sup_k\sigma_k$. Theorem~\ref{thm:JN}
goes the other way, so $K^*=\sup_k\sigma_k$~\cite[Thm.~1.2]{JatarNg2026b}. From a given pair, Jatar and Ng build polynomials $p$ with $m(p)$ close to $1/B(0)$, using Runge's theorem and Hilbert's lemniscate
theorem, which approximates Jordan curves by level curves of $|f|$ with polynomials $f$.
\end{remark}

\section{A construction of admissible pairs}\label{sec:construction}

For $a,b\in\D$ with $a\neq b$ put
\[
  J(a,b)=1+\frac{(1-|a|^2)(1-|b|^2)}{|a-b|^2}.
\]
Since $|1-\bar ab|^2-|a-b|^2=(1-|a|^2)(1-|b|^2)$, we have $1/|B_a(b)|^2=J(a,b)$. For $b\in\D$ let
$\varphi(w)=(w+b)/(1+\bar bw)$; it maps $\D$ onto $\D$, with $\varphi(0)=b$ and $\varphi'(0)=1-|b|^2$.

The idea of the next lemma is to start from a polynomial $Q$ without critical points in $\D$ and to divide out the Blaschke
factors $B_{a_j}$ of some of its zeros $a_1,\dots,a_k$ in $\D$. If the quotient $H$ is univalent, then $Q=H\prod_jB_{a_j}$ is a
univalent function times a Blaschke product, and the derivative of this product is $Q'$, which has no zero in $\D$ by the choice of $Q$; composition with the automorphism
$\varphi$ moves a further zero $b$ of $Q$ to $0$. The bound $1/B(0)=\prod_j1/|B_{a_j}(b)|$ is large when the $a_j$ are close
to $b$ in the pseudo-hyperbolic distance $|B_{a_j}(b)|$; what limits it is that $Q$ must keep its critical points out of $\D$
while $H$ stays univalent. For $k=1$ the lemma is~\cite[Lemma~6.2]{JatarNg2026b}.

\begin{lemma}\label{lem:kzero}
Let $k\ge1$ and let $Q$ be a polynomial such that $Q'$ has no zero in $\D$ and $Q$ has $k+1$ distinct zeros $b,a_1,\dots,a_k$ in
$\D$. Suppose that the polynomial
\[
  H(z)=Q(z)\prod_{j=1}^k\frac{1-\bar a_jz}{z-a_j}
\]
is univalent in $\D$. Put $N=(1-|b|^2)H'(b)$, $\eta=\prod_{j=1}^kB_{a_j}(b)$,
\[
  W=\frac{H\circ\varphi}{N},\qquad B=\frac{|\eta|}{\eta}\prod_{j=1}^kB_{a_j}\circ\varphi .
\]
Then $(W,B)$ is an admissible pair, $\deg B=k$, and
\[
  \frac1{B(0)^2}=\prod_{j=1}^kJ(a_j,b).
\]
\end{lemma}

\begin{proof}
Since the $a_j$ are distinct zeros of $Q$, $H$ is a polynomial. As $Q(b)=0$ and $b\neq a_j$ for every $j$, $H(b)=0$. As $H$ is
univalent, $H'(b)\neq0$, so $N\neq0$. Since $\varphi$ is a conformal self-map of $\D$, $W$ is univalent in $\D$, with
$W(0)=H(b)/N=0$ and $W'(0)=H'(b)\varphi'(0)/N=1$; so $W\in\cS$. Each $B_{a_j}\circ\varphi$ is a conformal automorphism of $\D$, hence
of the form $\lambda B_\gamma$ with $|\lambda|=1$ and $\gamma\in\D$; so $B$ is a finite Blaschke product of degree $k$. Moreover $\eta\neq0$, since $b\neq a_j$, and $B(0)=(|\eta|/\eta)\,\eta=|\eta|>0$. Since
$H\prod_jB_{a_j}=Q$, we have $WB=(|\eta|/(\eta N))\,Q\circ\varphi$, so
\[
  (WB)'=\frac{|\eta|}{\eta N}\,Q'(\varphi)\,\varphi',
\]
which has no zero in $\D$, because $\varphi(\D)=\D$, $Q'$ has no zero in $\D$ and $\varphi'$ has no zero at all. Finally
$1/B(0)^2=1/|\eta|^2=\prod_j1/|B_{a_j}(b)|^2=\prod_jJ(a_j,b)$.
\end{proof}

\section{Reduction to finite checks}\label{sec:certificate}

Lemma~\ref{lem:kzero} needs two facts that are not finite checks as they stand: that $H$ is univalent in $\D$, and that $Q'$ has
no zero in $\D$. This section reduces both to finitely many exact computations.

\subsection*{Univalence}
Let $H(z)=\sum_{\ell=0}^nh_\ell z^\ell$ be a polynomial. The \emph{Dieudonn\'e polynomials} of $H$ are
\[
  P_c(w)=\sum_{\ell=1}^nh_\ell\,U_{\ell-1}(c)\,w^{\ell-1}\qquad(c\in[-1,1]),
\]
where $U_{\ell-1}$ is the Chebyshev polynomial of the second kind, $U_{\ell-1}(\cos\theta)=\sin\ell\theta/\sin\theta$. For
$c=\cos\theta$ they satisfy $H(ze^{i\theta})-H(ze^{-i\theta})=2i\sin\theta\,zP_c(z)$; moreover $P_1=H'$, since
$U_{\ell-1}(1)=\ell$, and $P_c(0)=h_1$. Since $U_{\ell-1}(-c)=(-1)^{\ell-1}U_{\ell-1}(c)$, also $P_{-c}(w)=P_c(-w)$; in particular
$P_{-1}(w)=H'(-w)$. So if $-1<c<1$ and $P_c(z)=0$ with $0<|z|<1$, then $H$ takes the same value at the two distinct points
$ze^{\pm i\theta}$ of $\D$, and $H$ is not univalent in $\D$.
Dieudonn\'e's criterion~\cite{Dieudonne1931} (see also~\cite[Lemma~6.3]{JatarNg2026b}) is a converse: if no $P_c$ with
$c\in[-1,1]$ has a zero in $\D$, then $H$ is univalent in $\D$. It is usually stated for $H(0)=0$ and $H'(0)=1$, but it applies to every
polynomial $H$: the hypothesis gives $h_1=P_c(0)\neq0$, and neither adding a constant to $H$ (the $P_c$ do not involve $h_0$)
nor dividing $H$ by $h_1$ changes univalence or the zeros of the $P_c$.

That no $P_c$ has a zero in $\D$, for all $c$ in an interval, is not a finite check. The next lemma reduces it to the absence
of zeros on the unit circle, which Lemma~\ref{lem:certify} below tests with a resultant.

\begin{lemma}\label{lem:dieudonne}
Suppose that $H'$ has no zero in the closed disk $\overline\D$ and that no $P_c$ with $c\in[-1,1]$ has a zero on the unit circle.
Then $H$ is univalent in $\D$.
\end{lemma}

\begin{proof}
Since $P_c(0)=h_1=H'(0)\neq0$, no $P_c$ vanishes identically. Since no $P_c$ has a zero on the circle, the number
$\frac1{2\pi i}\oint_{|w|=1}P_c'(w)/P_c(w)\,dw$ of zeros of $P_c$ in $\D$ depends continuously on $c\in[-1,1]$; being an integer, it
is constant. At $c=1$ it is $0$, since $P_1=H'$. So no $P_c$ has a zero in $\D$, and Dieudonn\'e's criterion applies.
\end{proof}

\subsection*{Zeros in the closed disk}
For a polynomial $f(w)=\sum_{\ell=0}^ne_\ell w^\ell$ of \emph{formal degree} $n$ (that is, $e_n$ may vanish) put
$f^*(w)=w^n\overline{f(1/\bar w)}=\sum_{\ell=0}^n\bar e_{n-\ell}w^\ell$; on the circle, $|f^*|=|f|$.

\begin{lemma}[Schur--Cohn; see~\cite{Marden}]\label{lem:SC}
Let $f(w)=\sum_{\ell=0}^ne_\ell w^\ell$ with $n\ge1$, and put $Tf=\bar e_0\,f-e_n\,f^*$, of formal degree $n-1$, with constant term
$|e_0|^2-|e_n|^2$. If $|e_0|>|e_n|$, then $f$ and $Tf$ have the same zeros on the circle, and if $f$ has none there, the same number
of zeros in $\D$. Consequently, if $f_0=f$, $f_j=Tf_{j-1}$ (with $f_{j-1}$ at formal degree $n-j+1$), and the constant terms $\delta_j$ of $f_j$ $(1\le j\le n)$ are all
positive, then $f$ has no zero in $\overline\D$.
\end{lemma}

\begin{proof}
On the circle $|f^*|=|f|$. If $f(w)=0$ there, then $f^*(w)=0$ and $Tf(w)=0$; if $Tf(w)=0$ there, then $|e_0|\,|f(w)|=|e_n|\,|f(w)|$,
so $f(w)=0$. If $f$ has no zero on the circle, then $|e_nf^*|<|\bar e_0f|$ there, and Rouch\'e's theorem gives the same number of
zeros in $\D$ for $\bar e_0f$ and $Tf$. For the last claim, let $1\le j\le n$. The constant term $\delta_j$ of $f_j=Tf_{j-1}$ is
$|u_0|^2-|u_{n-j+1}|^2$, where $u_0$ and $u_{n-j+1}$ are the constant and the top coefficient of $f_{j-1}$, of formal degree
$n-j+1$. So $\delta_j>0$ is the hypothesis of the first claim for $f_{j-1}$. Now $f_n=\delta_n$ is a nonzero constant, so it
has no zeros; going back from $j=n$ to $j=1$, each $f_{j-1}$ has no zero on the circle and none in $\D$.
\end{proof}

\subsection*{The four checks}

\begin{lemma}\label{lem:certify}
Let $k\ge1$, let $Q$ be a polynomial of degree $n\ge2$, let $b,a_1,\dots,a_k\in\mathbb C$, and let
$H(z)=Q(z)\prod_{j=1}^k(1-\bar a_jz)/(z-a_j)$. Suppose:
\begin{enumerate}
\item[(D)] $|b|,|a_1|,\dots,|a_k|<1$, the points $b,a_1,\dots,a_k$ are pairwise distinct, and $Q(b)=Q(a_1)=\dots=Q(a_k)=0$.
\end{enumerate}
By (D), $H$ is a polynomial of degree at most $n$; let $P_c$ be its Dieudonn\'e polynomials. Suppose further:
\begin{enumerate}
\item[(C)] $Q'=ZV$, where $V$ is a polynomial without zeros in $\overline\D$ and $Z$ is a nonzero constant times
  $\prod_\nu(z-\zeta_\nu)^{\mu_\nu}$ (possibly an empty product), with all $|\zeta_\nu|=1$ and all $\mu_\nu$ positive integers;
\item[(R)] $\operatorname{Res}_w(P_c,P_c^*)\neq0$ for every $c\in[-1,1]$, where
  $P_c^*(w)=\sum_{\ell=1}^n\bar h_\ell\,U_{\ell-1}(c)\,w^{n-\ell}$ (for real $c$ this is $(P_c)^*$, with $P_c$ taken at formal
  degree $n-1$), and $\operatorname{Res}_w(P_c,P_c^*)$ is the determinant of the $(2n-2)\times(2n-2)$ Sylvester matrix of $P_c$
  and $P_c^*$, both taken at formal degree $n-1$;
\item[(S)] $H'$ has no zero in $\overline\D$.
\end{enumerate}
Then the pair $(W,B)$ of Lemma~\ref{lem:kzero} is admissible, $\deg B=k$, and $1/B(0)^2=\prod_{j=1}^kJ(a_j,b)$. Hence
$K^*\ge\prod_{j=1}^kJ(a_j,b)^{1/2}$.
\end{lemma}

\begin{proof}
Each $P_c$ has formal degree $n-1$. Let $c\in[-1,1]$ and suppose that
$P_c(w_0)=0$ for some $w_0$ with $|w_0|=1$. Since $1/\bar w_0=w_0$, we get $P_c^*(w_0)=w_0^{n-1}\overline{P_c(w_0)}=0$, so $w_0$ is
a common zero of $P_c$ and $P_c^*$, and the resultant vanishes at $c$ (a common zero makes the Sylvester matrix singular, at any
formal degrees). This contradicts (R). So no $P_c$ with $c\in[-1,1]$ has a zero on the circle, and by (S) and
Lemma~\ref{lem:dieudonne}, $H$ is univalent in $\D$. By (C), $Q'$ has no zero in $\D$. So Lemma~\ref{lem:kzero} applies, and
Theorem~\ref{thm:JN} gives $K^*\ge1/B(0)$.
\end{proof}

The labels (D), (C), (R), (S) stand for the data, the critical points of $Q$, the resultant, and the Schur--Cohn test for $H'$.
Since the $h_\ell$ are fixed and each $U_{\ell-1}$ is a polynomial, the formulas for $P_c$ and $P_c^*$ make sense for every $c$, and
$\operatorname{Res}_w(P_c,P_c^*)$ is a polynomial in $c$, so (R) is a statement about one polynomial
in one real variable. In (C) and (S) the absence of zeros in $\overline\D$ is checked with Lemma~\ref{lem:SC}, applied to $V$ and
to $H'$. Lemma~\ref{lem:SC} can only show that a polynomial has no zero in the closed disk, while the $Q'$ of
Section~\ref{sec:pair} has a zero on the circle, at $z=1$; this is why (C) splits off the factor $Z$.

\section{Proof of Theorem~\ref{thm:intro}}\label{sec:pair}

The polynomial $Q$ of our pair has degree $18$, and we describe it through its critical points. Fifteen of its seventeen
critical points are prescribed: $z=1$, with
multiplicity $5$, and ten Gaussian rationals $\rho_j$; the other two, the zeros of a quadratic $G$, are then fixed by requiring
that $Q$ vanish at $a_1$ and $a_2$ as well as at $b$. The numbers $b$, $a_1$, $a_2$, $\rho_1,\dots,\rho_{10}$ below are Gaussian rationals whose denominators are powers of $2$; $G$, $Q$ and $H$ are determined by them exactly.
These thirteen numbers were found by a numerical search that made $1/B(0)$ large (see Remark~\ref{rem:margins}), with the degree $18$ and the critical point of order $5$ at $z=1$ held fixed, and were then rounded; the proof uses only the printed numbers.
Let
\[
  b=-\tfrac{3238273}{16777216}+\tfrac{6869081}{8388608}\,i,\qquad a_1=-\tfrac{4425427}{16777216}-\tfrac{256269}{2097152}\,i,\qquad
  a_2=\tfrac{2126359}{8388608}-\tfrac{6838355}{8388608}\,i,
\]
and let $\rho_1,\dots,\rho_{10}$ be the Gaussian rationals
\begin{align*}
\rho_1 &= \tfrac{524767}{524288}+\tfrac{3303}{1048576}\,i, &
\rho_2 &= \tfrac{262319}{262144}+\tfrac{3785}{1048576}\,i, &
\rho_3 &= \tfrac{510667}{1048576}+\tfrac{596603}{524288}\,i,\\
\rho_4 &= \tfrac{140827}{1048576}+\tfrac{1177373}{1048576}\,i, &
\rho_5 &= -\tfrac{20639}{32768}+\tfrac{439225}{524288}\,i, &
\rho_6 &= -\tfrac{105435}{131072}-\tfrac{652651}{1048576}\,i,\\
\rho_7 &= -\tfrac{291711}{524288}-\tfrac{113639}{131072}\,i, &
\rho_8 &= -\tfrac{96673}{524288}-\tfrac{1084035}{1048576}\,i, &
\rho_9 &= \tfrac{524719}{524288}-\tfrac{3195}{262144}\,i,\\
\rho_{10} &= \tfrac{262337}{262144}-\tfrac{4087}{1048576}\,i .
\end{align*}
Put $L(t)=(t-1)^5\prod_{j=1}^{10}(t-\rho_j)$. There is a unique pair $(g_0,g_1)$ of Gaussian rationals such that the quadratic
$G(t)=t^2+g_1t+g_0$ satisfies
\[
  \int_b^{a_1}G(t)L(t)\,dt=\int_b^{a_2}G(t)L(t)\,dt=0.
\]
This is a linear system in $g_0,g_1$ with nonzero determinant; the real and imaginary parts of $g_0$ and $g_1$ have denominators of $451$
to $458$ digits. Define
\[
  Q(z)=18\int_b^zG(t)L(t)\,dt,\qquad\text{so that}\qquad Q'(z)=18\,(z-1)^5\,G(z)\prod_{j=1}^{10}(z-\rho_j).
\]
Since $GL$ is monic of degree $17$, $Q$ is a monic polynomial of degree $18$; $Q(b)=0$ by definition, and the two conditions
on $G$ say exactly that $Q(a_1)=Q(a_2)=0$. We put $V(z)=18\,G(z)\prod_j(z-\rho_j)$, of degree
$12$, and $H(z)=Q(z)(1-\bar a_1z)(1-\bar a_2z)/((z-a_1)(z-a_2))$, a polynomial of degree $18$. Numerically the zeros of $G$ are
\mbox{$1.00000688\ldots-0.00152261\ldots\,i$} and \mbox{$-0.41009053\ldots+1.04265219\ldots\,i$}. The exact coefficients of $Q$, $Q'$, $V$ and $H$
are in the repository named on the first page. Figure~\ref{fig:pair} shows the configuration: ten of the
seventeen critical points of $Q$, counted with multiplicity, lie within $0.0123$ of $z=1$ (the zero of order $5$, the first zero
of $G$, and $\rho_1$, $\rho_2$, $\rho_9$, $\rho_{10}$), and the other seven have moduli between $1.017$ and $1.238$. The two
factors of $\Lambda=J(a_1,b)\,J(a_2,b)$ are $J(a_1,b)=1.30038\ldots$ and $J(a_2,b)=1.02761\ldots$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=1.45,baseline=(current bounding box.center),
    zeroQ/.style={circle,fill,inner sep=1.3pt},
    crit/.style={cross out,draw,thick,inner sep=1.6pt}]
  \draw[gray!40,thin] (-1.25,0)--(1.25,0) (0,-1.2)--(0,1.25);
  \draw[thick] (0,0) circle (1);
  \node[zeroQ,label={[label distance=-1pt]below:$b$}] at (-0.1930,0.8189) {};
  \node[zeroQ,label={[label distance=-1pt]below:$a_1$}] at (-0.2638,-0.1222) {};
  \node[zeroQ,label={[label distance=-1pt]above:$a_2$}] at (0.2535,-0.8152) {};
  \foreach \pt in {(0.4870,1.1379),(0.1343,1.1228),(-0.6299,0.8378),(-0.8044,-0.6224),
                   (-0.5564,-0.8670),(-0.1844,-1.0338),(-0.4101,1.0427)}
    \node[crit] at \pt {};
  \node[crit,very thick,inner sep=3.2pt] at (1,0) {};
  \node[below right] at (1.04,-0.02) {$1$};
\end{tikzpicture}
\hspace{0.05\textwidth}
\includegraphics[width=0.32\textwidth,valign=c]{figures/fig_image.pdf}
\caption{Left: the data of this section. The dots are the zeros $b$, $a_1$, $a_2$ of $Q$ in $\D$, and the crosses are the $17$ critical
points of $Q$, counted with multiplicity; none lies in $\D$. The large cross at $z=1$ stands for the ten of them within
$0.0123$ of $1$, named in the text; the small crosses are the other seven. Right: the image $H(\D)=N\,W(\D)$,
computed numerically and shown without its scale. The dot is $H(b)=0$, next to the tip of a narrow inlet whose two sides almost touch (Remark~\ref{rem:margins}).}\label{fig:pair}
\end{figure}

\begin{figure}[t!]
\centering
\includegraphics[width=0.86\textwidth]{figures/fig_margin.pdf}
\caption{The margin of $P_c$, that is, the distance from the unit circle to the nearest zero of $P_c$ (Remark~\ref{rem:margins}), computed numerically for $0\le c\le1$ and drawn on a logarithmic scale. Since
$P_{-c}(w)=P_c(-w)$, the curve for $-1\le c\le0$ is the mirror image of this one. Check (R) proves that the curve never reaches $0$. Its
deep dips are the places where zeros of $P_c$ are pushed against the circle.}\label{fig:margin}
\end{figure}

\begin{theorem}\label{thm:main}
For these data, (D), (C) with $Z=(z-1)^5$, (R) and (S) of Lemma~\ref{lem:certify} hold, with $k=2$ and $n=18$. Hence the pair
$(W,B)$ of Lemma~\ref{lem:kzero} is admissible, $\deg B=2$, and $1/B(0)^2=J(a_1,b)\,J(a_2,b)=\Lambda$, the rational number of
Theorem~\ref{thm:intro}; so $K^*\ge\sqrt\Lambda>1.1559837$.
\end{theorem}

\begin{proof}
Each of the four facts reduces to finitely many exact computations over $\mathbb Q(i)$, which we carry out by computer, from
the numbers printed above, as follows. We first solve the linear system for $g_0,g_1$ and expand $Q$, $Q'$ and $H$ into exact lists
of coefficients; all the checks are made on these lists. The programs and their output are in the repository named on
the first page; the whole computation takes about eight minutes on one processor core.
\begin{enumerate}
\item[(D)] We compute $|b|^2$, $|a_1|^2$, $|a_2|^2$ exactly, compare them with $1$, and check that the three points are
  distinct and that $Q$ vanishes at each of them. We also check that the coefficient list of $Q'$ is that of the derivative of $Q$, and that
  $H(z)(z-a_1)(z-a_2)=Q(z)(1-\bar a_1z)(1-\bar a_2z)$.
\item[(C)] We divide $Q'$ by $(z-1)^5$ exactly, with remainder $0$, and apply Lemma~\ref{lem:SC} to the quotient $V$: the
  $12$ numbers $\delta_j$ are positive.
\item[(R)] After multiplying $H$ by a positive integer, so that its coefficients are Gaussian integers (this multiplies the
  resultant by a positive constant), we compute $F(c)=\operatorname{Res}_w(P_c,P_c^*)$ as an exact polynomial in $c$. The
  resultant is the determinant of a $34\times34$ Sylvester matrix whose entries are polynomials in $c$ of degree at most $17$,
  so $F$ has degree at most $578$, and its values at $579$ points determine it. We compute the determinant at the $581$
  integer points $c=0,1,\dots,580$, where the entries are Gaussian integers since each $U_{\ell-1}$ has integer coefficients. We
  work modulo the $1128$ largest primes $r\equiv1\pmod4$ below $2^{62}$, mapping $i$ to each of the two square roots of $-1$ modulo $r$ (the two images give the real and imaginary parts modulo $r$), and recover the values
  exactly by the Chinese remainder theorem: Hadamard's inequality bounds the real and imaginary parts at every point by $2^E$ with $E=69921$, and the product of the primes exceeds $2^{E+2}$. The
  imaginary parts of all $581$ values are $0$; since $F$ has degree at most $578$, $F$ has real coefficients. We
  interpolate $F$ from its values at $579$ of the points, check the result at the other two, and find that $F$ has degree
  $578$. Finally $F(\pm1)\neq0$, and $F$ has no zero in $(-1,1)$: we
  split $[-1,1]$ by repeated bisection, checking that $F$ does not vanish at any midpoint, until on each piece $[c_0,c_1]$ the
  coefficients of $(1+x)^{578}F\bigl((c_0+c_1x)/(1+x)\bigr)$ have no sign change; since
  $x\mapsto(c_0+c_1x)/(1+x)$ maps $(0,\infty)$ onto $(c_0,c_1)$, Descartes' rule of signs shows that $F$ has no zero in $(c_0,c_1)$. For our $F$ this takes $47$ applications of Descartes' rule, $24$ of them on final subintervals.
\item[(S)] We apply Lemma~\ref{lem:SC} to $H'$, of degree $17$: the $17$ numbers $\delta_j$ are positive.
\end{enumerate}
We also check that $J(a_1,b)\,J(a_2,b)$ equals the rational number $\Lambda$ of Theorem~\ref{thm:intro}. In exact
arithmetic, $\Lambda-1.1559837^2=6.75\ldots\cdot10^{-8}>0$, so $\sqrt\Lambda>1.1559837$. Lemma~\ref{lem:certify} gives the rest.
\end{proof}

\begin{remark}[The margins]\label{rem:margins}
The zeros of $V$, $H'$ and the $P_c$ lie outside $\overline\D$. We call the distance from the unit circle to the nearest zero of
such a polynomial its \emph{margin}. Some margins are very small, which is why every step is done in exact arithmetic. They are small because the data
were chosen to make $1/B(0)$ large, and, as explained before Lemma~\ref{lem:kzero}, what limits $1/B(0)$ is that
these zeros must stay out of $\D$. The zero of $V$ nearest to the circle, a zero of $G$, has modulus
$1.00000804\ldots$. The zero of $H'$ nearest to the circle has modulus
$1.00001141\ldots$; since $P_{\pm1}(w)=H'(\pm w)$, this gives the margin at $c=\pm1$. Numerically the zeros of the $P_c$ come closest
to the circle near $c=\pm0.9231$, within about $7.03\cdot10^{-6}$; see Figure~\ref{fig:margin}. A small margin has a geometric
meaning. For $-1<c<1$ and $c=\cos\theta$, a zero $w$ of $P_c$ gives $H(we^{i\theta})=H(we^{-i\theta})$ with $|w|>1$; so when $|w|$ is close to $1$,
two points of the boundary curve of $H(\D)$ nearly coincide. Numerically, at the dips of Figure~\ref{fig:margin} this happens along the narrow
inlet of Figure~\ref{fig:pair}, whose two sides almost touch.
\end{remark}

The degree statement of Theorem~\ref{thm:intro} rests on the monotonicity of $K(d)$, which is due to
Crane~\cite{Crane2006} (see also~\cite[proof of Cor.~4.6]{JatarNg2026b}); we include the short proof.

\begin{lemma}[Crane]\label{lem:mono}
$K(d+1)\ge K(d)$ for every $d\ge2$.
\end{lemma}

\begin{proof}
Let $p\in\mathcal P_d$, and for $\varepsilon\neq0$ put $p_\varepsilon(z)=p(z)+\varepsilon z^{d+1}$, which lies in
$\mathcal P_{d+1}$. As $\varepsilon\to0$, $d-1$ of the $d$ critical points of $p_\varepsilon$, counted with multiplicity, tend to
those of $p$, and the remaining one, $\beta_\varepsilon$, tends to $\infty$. The first claim follows
from Hurwitz's theorem, as $p_\varepsilon'\to p'$ locally uniformly; the second because the product of the $d$ critical points of
$p_\varepsilon$ has modulus $1/((d+1)|\varepsilon|)\to\infty$, as $p_\varepsilon'(0)=1$, while the other $d-1$ stay bounded. Since $p_\varepsilon'(\beta_\varepsilon)=0$ gives
$\varepsilon\beta_\varepsilon^d=-p'(\beta_\varepsilon)/(d+1)$, we have
\[
  \frac{p_\varepsilon(\beta_\varepsilon)}{\beta_\varepsilon}=\frac{p(\beta_\varepsilon)}{\beta_\varepsilon}
  -\frac{p'(\beta_\varepsilon)}{d+1},
\]
and if $\alpha$ is the leading coefficient of $p$, the right side is $\alpha\beta_\varepsilon^{d-1}/(d+1)+O(\beta_\varepsilon^{d-2})$,
which tends to $\infty$ in modulus, since $d\ge2$. As the critical points of $p$ are nonzero, it follows that
$m(p_\varepsilon)\to m(p)$. Hence $K(d+1)\ge m(p)$ for every $p\in\mathcal P_d$, and $K(d+1)\ge K(d)$.
\end{proof}

\begin{corollary}\label{cor:Kd}
$K(d)>1.1559837$ for all sufficiently large $d$.
\end{corollary}

\begin{proof}
Let $A=1.1559837$. By Theorem~\ref{thm:main}, $A<K^*=\sup_dK(d)$, so $K(d_0)>A$ for some $d_0$. By Lemma~\ref{lem:mono},
$K(d)>A$ for every $d\ge d_0$.
\end{proof}

The proof gives no explicit value of $d_0$, since Theorem~\ref{thm:JN} does not bound the degree of the polynomial it gives. Theorem~\ref{thm:main} and Corollary~\ref{cor:Kd} prove Theorem~\ref{thm:intro}.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

The author is immensely grateful to Edward Crane for mentorship, and for feedback and suggestions that greatly improved this work
and its exposition.

{\raggedright

}


\begin{thebibliography}{99}
\bibitem{LeanMVP2026} T.~Adamczewski, Smale's mean value conjecture ($K = 1$): disproof, GitHub
  repository, 2026, \url{https://github.com/tadamcz/mean-value-problem}
\bibitem{AdamczewskiColbrook2026} T.~Adamczewski and M.~J.~Colbrook, From boundary geometry to counterexamples in Smale's mean
  value problem, arXiv:2610.36158v1, 2026.
\bibitem{BeardonMindaNg2002} A.~F.~Beardon, D.~Minda and T.~W.~Ng, Smale's mean value conjecture and the hyperbolic metric,
  \emph{Math. Ann.} \textbf{322} (2002), 623--632.
\bibitem{ConteFujikawaLakic2007} A.~Conte, E.~Fujikawa and N.~Lakic, Smale's mean value conjecture and the coefficients of univalent
  functions, \emph{Proc. Amer. Math. Soc.} \textbf{135} (2007), no.~10, 3295--3300.
\bibitem{Crane2006} E.~Crane, Extremal polynomials in Smale's mean value conjecture, \emph{Comput. Methods Funct. Theory}
  \textbf{6} (2006), no.~1, 145--163.
\bibitem{Crane2007} E.~Crane, A bound for Smale's mean value conjecture for complex polynomials, \emph{Bull. Lond. Math. Soc.}
  \textbf{39} (2007), no.~5, 781--791.
\bibitem{Dieudonne1931} J.~Dieudonn\'e, Recherches sur quelques probl\`emes relatifs aux polyn\^omes et aux fonctions born\'ees
  d'une variable complexe, \emph{Ann. Sci. \'Ecole Norm. Sup. (3)} \textbf{48} (1931), 247--358.
\bibitem{FujikawaSugawa2006} E.~Fujikawa and T.~Sugawa, Geometric function theory and Smale's mean value conjecture, \emph{Proc.
  Japan Acad. Ser. A Math. Sci.} \textbf{82} (2006), no.~7, 97--100.
\bibitem{GoelK4} D.~Goel, Smale's mean value constant (1981) equals 4, 2026, Hexagon \url{https://hexagonmath.org/2611.00282} and
  Zenodo \url{https://doi.org/10.5281/zenodo.24069884} with Palomar entry
  \url{https://palomar-registry.org/entry?id=PALOMAR-2026-11-12-000015&version=1}
\bibitem{GoelLong} D.~Goel, Smale's mean value constant (1981) exceeds 1.1559, and other miscellanea, 2026,
  Hexagon \url{https://hexagonmath.org/2611.00306} and Zenodo \url{https://doi.org/10.5281/zenodo.23597020}
\bibitem{JatarNg2026b} A.~Jatar and T.~W.~Ng, Smale's mean value constant and admissible univalent Blaschke pairs,
  arXiv:2610.21472v2, 2026.
\bibitem{Marden} M.~Marden, \emph{Geometry of Polynomials}, 2nd ed., Math. Surveys 3, Amer. Math. Soc., Providence, RI, 1966.
\bibitem{RahmanSchmeisser2002} Q.~I.~Rahman and G.~Schmeisser, \emph{Analytic Theory of Polynomials}, London Math. Soc. Monographs
  (N.S.) 26, Oxford Univ. Press, 2002.
\bibitem{Smale1981} S.~Smale, The fundamental theorem of algebra and complexity theory, \emph{Bull. Amer. Math. Soc. (N.S.)}
  \textbf{4} (1981), 1--36.
\bibitem{Smale2000} S.~Smale, Mathematical problems for the next century, in \emph{Mathematics: Frontiers and Perspectives}
  (V.~Arnold, M.~Atiyah, P.~Lax and B.~Mazur, eds.), Amer. Math. Soc., Providence, RI, 2000, 271--294.
\bibitem{Tischler1989} D.~Tischler, Critical points and values of complex polynomials, \emph{J. Complexity} \textbf{5} (1989),
  no.~4, 438--456.
\end{thebibliography}
\end{document}